\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{15586A}
\usepackage[colorlinks,allcolors=ink,pdfauthor={Adam Guetz},pdftitle={Four Laws of a Folded Sheet: Spirals, Conformal Maps, and Collisions Along a Line}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\lt}{\tilde\lambda}
\newcommand{\hc}{\hat c}
\newcommand{\hC}{\hat C}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{^{\mathsf T}}
\DeclareMathOperator{\trace}{trace}
\DeclareMathOperator{\im}{Im}
\graphicspath{{figures/}}
\pdftrailerid{}
\newtheoremstyle{plainer}{6pt}{4pt}{\normalfont}{}{\bfseries}{.}{.45em}{}
\theoremstyle{plainer}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newenvironment{parts}{\begin{enumerate}\setlength{\itemsep}{1pt}}{\end{enumerate}}
\title{Four Laws of a Folded Sheet\\[6pt]\large Spirals, conformal maps, and collisions along a line}
\author{Adam Guetz\thanks{Learned Response Labs; ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}; \href{mailto:learnedresponselabs@gmail.com}{\nolinkurl{learnedresponselabs@gmail.com}}. See ``A note on process'' for authorship and review status.}}
\date{December 25, 2026}
\begin{document}
\maketitle

\begin{abstract}
Some creased sheets of paper fold flat along all their creases at once. The sheets in this paper come from the positive Grassmannian: their creases form plabic tilings, and each corner is named by $k$ of $n$ labels. Such a sheet is also a picture of colliding particles without mass. Every crease is a particle, every facet is a collision, and momentum is conserved because the facets close up. We give each label a number, and each particle an extra charge, the difference of the numbers of two labels. When can all charges of the conformal group be conserved in every collision? If they can, we call the $n$ numbers a law of the sheet. A law exists exactly if the sheet is a stationary point of a sum of logarithms of side lengths. Conformal maps keep the laws, under a condition on signs. For $3\le k\le n-3$ no sheet has more than four independent laws, apart from constants. One formula gives sheets with four laws. It takes the product of $t-v_i$ over the labels $i$ of a corner, for $n$ real numbers $v_i$, at the zeros of two quadratic polynomials. Critical sheets are one case, and a family of spirals is another. In all these sheets each label acts as a conformal map, and these maps commute. For $4\le k\le n-4$ and for $n=7$, every sheet with four laws is a conformal image of a sheet from this formula. The last part is about collisions in which all outer particles move along one line. Then the two directions do not know of each other: the space of outlines is a product, and so is the tree amplitude of planar $\mathcal N=4$ super Yang--Mills theory. Two simple crease patterns, triangles around one point, fold each of these outlines in exactly one way. Every other crease pattern folds it in no way or in infinitely many ways.
\end{abstract}

\section{A sheet as a picture of collisions}\label{intro}

Figure~\ref{strands} shows a creased sheet of paper that folds flat along all its creases at once. Its corners have names, and each name is a set of three of the labels $1,\dots,6$. Sheets like this come from the positive Grassmannian \cite{Postnikov,Galashin}, and they are pictures of collisions \cite{ABCGPT,Galashin}. Here is how to read them. A crease is a straight line on the open sheet and on the folded one. Take the step from one end of the crease to the other in both pictures. Together, the two steps are a vector with four components, two for space and two for time. Folding keeps lengths, so both parts are equally long, as in the momentum of a particle without mass. So every crease is such a particle, and every facet is a collision of the particles on its sides. The facet closes up on both sheets, and this says that momentum is conserved. The outer sides are the particles that come in and go out. (There are two time directions here, so nobody can watch such a collision.)

\begin{figure}[ht]\centering
\includegraphics[width=.86\linewidth]{strands}
\caption{A sheet with $n=6$ and $k=3$, open and folded flat. Folding turns the light facets, and it turns the dark ones over. The name $235$ stands for the set $\{2,3,5\}$. The strands of the labels $5$ (orange) and $6$ (gold) cross on the marked crease from $235$ to $236$, so the particle on this crease gets the extra charge $\nu_6-\nu_5$. The folded outline is orange, too.}\label{strands}
\end{figure}

A particle without mass has more than a momentum. It has an angular momentum, and further charges that belong to the conformal group. Are they conserved in every collision, too? One way is trivial: let all particles meet in one point. We ask for more, and we use the labels for this. Each label $i$ has a path through the sheet, its \emph{strand}, and on every crease two strands cross. We give every label a number $\nu_i$, and every particle an extra charge, the difference of the numbers of its two strands. Amplitudes with such extra charges are known in physics \cite{FLS,BHLY}. If all charges can be conserved in all collisions at once, we call $\nu_1,\dots,\nu_n$ a \emph{law} of the sheet. Section~\ref{lawsec} has the definition. If all $\nu_i$ are equal, there are no extra charges, and the trivial way is left. So constant numbers are always a law, and we do not count them.

Which sheets have laws, and how many? A sheet has the law $\nu$ exactly if it is a stationary point of a sum of logarithms of side lengths, among all sheets with its outline (Theorem~\ref{laws}). Conformal maps keep the laws, under a condition on signs (Lemma~\ref{conformal}). Let $k$ be the number of labels at each corner. For $3\le k\le n-3$ no sheet has more than four laws, and for $4\le k\le n-4$ all sheets with four laws come from one formula, up to conformal maps (Theorems~\ref{formula} and~\ref{four}). In the sheets from this formula every label acts as a conformal map, all these maps commute, and the corner $S$ is the image of one starting point under the maps of the labels in $S$. The simplest case are the critical sheets \cite{GalashinC,OneCircle}, for which the maps shift the open sheet. In the next case they turn it around a point and stretch it, and the sheet becomes a spiral.

Section~\ref{linesec} is about collisions in which all outer particles move along one line. The outlines of these sheets are known as perfect. Galashin asks whether they belong to some quantum field theory, and whether they have tilings \cite[Question~9.21]{Galashin}. For the first question we use known formulas: these outlines are a special case of the usual theory, and in the lowest order the amplitude is a product with one factor for each direction. For the second question, two very simple crease patterns can fold all perfect outlines (Theorem~\ref{line}).

Section~\ref{known} says what was known before and what is open. The proofs are in the appendices.

\section{Sheets and their laws}\label{lawsec}

\paragraph{Crease patterns.} Let $2\le k\le n-2$, and put the labels $1,\dots,n$ in this order around a circle. We count labels modulo $n$, and we write $S+a$ and $S-a$ for $S\cup\{a\}$ and $S\setminus\{a\}$. Two sets $S$ and $T$ of $k$ labels are \emph{weakly separated} if a chord of the circle separates the labels that belong only to $S$ from those that belong only to $T$. A \emph{crease pattern} is a largest collection of sets of $k$ labels, any two of them weakly separated. Its sets are the \emph{corners}. There are $k(n-k)+1$ of them, among them the \emph{outer corners} $I_a=\{a,\dots,a+k-1\}$.
\begin{itemize}\setlength{\itemsep}{1pt}
\item A set $K$ of $k-1$ labels gives a white facet. Its corners are the sets $K+a$ in the pattern.
\item A set $L$ of $k+1$ labels gives a black facet. Its corners are the sets $L-a$ in the pattern.
\item If there are fewer than three such corners, there is no facet.
\end{itemize}
The facets form a tiling of an $n$-gon with the corners $I_1,\dots,I_n$, called a plabic tiling \cite{OPS}. A \emph{crease} is a side between a white facet $K$ and a black facet $L=K+a+b$. It joins the corners $K+a=L-b$ and $K+b=L-a$. We direct it from $K+a$ to $K+b$ such that $b$ is the next label after $a$ among the corners of $K$. The strands of $a$ and $b$ cross on this crease. The other sides are the \emph{outer sides}, from $I_a$ to $I_{a+1}$. Such a side lies on one facet, which is $K_a=I_a\cap I_{a+1}$ or $L_a=I_a\cup I_{a+1}$, and no facet has two outer sides.

\paragraph{Sheets.} In a \emph{sheet}, each corner $S$ has a place $x_S$ on the open sheet and a place $y_S$ on the folded one. Both are complex numbers, with the following properties.
\begin{itemize}\setlength{\itemsep}{1pt}
\item On the open sheet, every facet is a strictly convex polygon. Its corners $K+a$ or $L-a$ run counterclockwise in the order of the labels $a$.
\item Folding turns the white facets, and it turns the black facets over. So $y_S=\eps x_S+c$ at the corners of a white facet and $y_S=\eps\overline{x_S}+c$ at the corners of a black one, where the numbers $\eps$ with $\abs\eps=1$ and $c$ belong to the facet.
\item At each inner corner the angles of the white facets add up to $\pi$, and so do those of the black facets. At each outer corner both sums lie between $0$ and $\pi$.
\end{itemize}
Such sheets were introduced in \cite{KLRR,CLR}. Galashin showed how they correspond to points of the positive Grassmannian \cite[Theorem~1.3]{Galashin}. It follows that a sheet has a place for every set $S$ of $k$ labels, and that all these places together form a sheet for every crease pattern \cite[Lemma~1]{WhichSheet}. Two sheets have the same \emph{outline} if their outer corners have the same places. The sheets with one outline form a family of dimension $(k-2)(n-k-2)$.

\paragraph{Places as matrices.} We write a place $(x,y)$ as a real $2\times2$ matrix $M$ with the entries $m_{11}$, $m_{12}$, $m_{21}$ and $m_{22}$, where
\begin{equation}\label{matrix}
x=(m_{11}+m_{22})+i(m_{12}-m_{21}),\qquad y=(m_{11}-m_{22})+i(m_{12}+m_{21}),\qquad\abs x^2-\abs y^2=4\det M .
\end{equation}
We call $4\det(M-M')$ the \emph{distance square} of two places. It is $0$ for two corners of one facet, because folding keeps their distance. So here $M-M'$ has rank one, and it is a product $lm$ of a column $l$ and a row $m$. Read them as the complex numbers $l_1+il_2$ and $m_1+im_2$. Then \eqref{matrix} says $x=\overline lm$ and $y=lm$. For example, the column $\binom12$ and the row $(3,1)$ have the product $\bigl(\begin{smallmatrix}3&1\\6&2\end{smallmatrix}\bigr)$. With $l=1+2i$ and $m=3+i$ this is a step by $x=5-5i$ on the open sheet and by $y=1+7i$ on the folded one, and both steps have the length $\sqrt{50}$. Folding a white facet multiplies all its directions by one number, and this number is $l/\overline l$. So a white facet $K$ has one column $l_K$ for all its sides, up to factors. In the same way, a black facet $L$ has one row $m_L$. For the crease $e$ from $K+a$ to $K+b$ with $L=K+a+b$ there is a real number $s_e\ne0$ with
\begin{equation}\label{momentum}
M_{K+b}-M_{K+a}=s_e\,l_Km_L .
\end{equation}
From now on, we fix the columns $l_K$ and the rows $m_L$ for all facets of a sheet.

\paragraph{Charges and laws.} The matrix \eqref{momentum} is the momentum of the particle on the crease. The full set of charges of a particle without mass is a $4\times4$ matrix of rank one,
\begin{equation}\label{charge}
J_e=s_e\begin{pmatrix}l_K\\\mu_K\end{pmatrix}\begin{pmatrix}\pi_L&m_L\end{pmatrix}=s_e\begin{pmatrix}l_K\pi_L&l_Km_L\\\mu_K\pi_L&\mu_Km_L\end{pmatrix},
\end{equation}
with one more column $\mu_K$ and one more row $\pi_L$ of two real numbers each. Its upper right block is the momentum. The other blocks contain the angular momentum, the charge of scalings and the special conformal charges, and the trace is the extra charge.

Real numbers $\nu_1,\dots,\nu_n$ are a \emph{law} of the sheet if there are a column $\mu_K$ for every white facet and a row $\pi_L$ for every black facet such that
\begin{itemize}\setlength{\itemsep}{1pt}
\item $\trace J_e=\nu_b-\nu_a$ for the crease $e$ from $K+a$ to $K+b$, for every crease, and
\item for every facet without an outer side, the matrices $J_e$ of its sides add up to $0$.
\end{itemize}
(At a facet with an outer side, the outer particle takes what is missing.) These conditions are linear in all unknown numbers, so the laws of a sheet form a linear space. The constants $\nu_1=\dots=\nu_n$ belong to it, with $\mu_K=0$ and $\pi_L=0$. We do not count them: a sheet has $d$ laws if this space has the dimension $d+1$.

\begin{theorem}[Laws and stationary points]\label{laws}
The numbers $\nu_1,\dots,\nu_n$ are a law of a sheet exactly if, among all sheets with its outline, the sheet is a stationary point of
\begin{equation}\label{total}
F_\nu=\sum_K\sum_{j=1}^m(\nu_{a_{j+1}}-\nu_{a_j})\log\abs{x_{K+a_{j+1}}-x_{K+a_j}} .
\end{equation}
Here $K$ runs over all white facets, $K+a_1,\dots,K+a_m$ are the corners of $K$ in their order, and $a_{m+1}=a_1$.
\end{theorem}

The total \eqref{total} is studied in \cite{WhichSheet}, where a stationary sheet is called balanced. It is the same for all crease patterns of a sheet \cite[Theorem~9]{WhichSheet}, so the laws do not depend on the crease pattern either. In the integral for an amplitude with extra charges, \eqref{total} is the exponent that the extra charges bring in \cite{FLS,BHLY}. If the charges are large, it is natural to look for the main contributions at the stationary points, but the path of integration and its ends matter, too.

How many laws are there? The sheets with one outline form a family of dimension $(k-2)(n-k-2)$, and each direction gives one linear condition on $n$ numbers. So every sheet has at least
\begin{equation}\label{atleast}
n-1-(k-2)(n-k-2)
\end{equation}
laws. For $k=2$ and for $k=n-2$ only one sheet belongs to each outline, and all numbers are laws. The random sheets that we tested had as many laws as \eqref{atleast} says, for example three for $n=8$ and $k=4$, two for $n=9$ and $k=4$, and none for $n=10$ and $k=5$.

\paragraph{Conformal maps.} An invertible real $4\times4$ matrix $H$ with the $2\times2$ blocks $A$, $B$, $E$ and $D$ acts on places by
\begin{equation}\label{map}
M\mapsto(AM+B)(EM+D)^{-1},\qquad H=\begin{pmatrix}A&B\\E&D\end{pmatrix} .
\end{equation}
These are the \emph{conformal maps}. Shifts $M+B$ belong to them, the maps $AMD^{-1}$, and the inversion $M^{-1}$. We can also see a place $M$ as the plane of all vectors $\binom{M\eta}\eta$ in $\R^4$ with $\eta\in\R^2$. This is a line in the projective space of dimension $3$, and we call it the \emph{line of} $M$. Then $H$ acts as a linear map. Two places have the distance square $0$ exactly if their lines meet. The lines of the corners of a white facet lie in one plane, and those of a black facet pass through one point.

\begin{lemma}[Conformal maps keep laws]\label{conformal}
Let $M_S$ be the places of the corners of a crease pattern in a sheet. Take a conformal map \eqref{map} with $\det H>0$ and $\det(EM_S+D)>0$ for all these corners. Then the images of the $M_S$ form a sheet with the same crease pattern, and both sheets have the same laws.
\end{lemma}

That sheets can be inverted was expected by Galashin \cite[Remark~7.13]{Galashin}, and for inversions the lemma is \cite[Theorem~11(c)]{WhichSheet}. Two different conformal groups occur in this section. The maps \eqref{map} move the places of the corners, whose differences are the momenta. The charges \eqref{charge} belong to the space in which the particles move. In physics, the first symmetry is called dual conformal symmetry, and both together generate the Yangian \cite{DHP}.

\section{One formula with four laws}\label{formulasec}

Take real numbers $v_1<\dots<v_n$, one for each label, and two real polynomials $P_1(t)=t^2+p_1t+q_1$ and $P_2(t)=t^2+p_2t+q_2$ that are positive at all $v_i$. For a set $S$ of labels let $f_S(t)$ be the product of the factors $t-v_i$ with $i\in S$, and let
\begin{equation}\label{F}
F_S(r,s)=\frac1{r-s}\Bigl(\frac{f_S(r)}{f_S(s)}-1\Bigr) .
\end{equation}
The polynomial $f_S(r)-f_S(s)$ is divisible by $r-s$, so $F_S$ is a polynomial in $r$ and $s$, divided by $f_S(s)$. Now read $r$ as a zero of $P_1$ and $s$ as a zero of $P_2$. That is, compute modulo $P_1(r)$ and modulo $P_2(s)$. None of the $v_i$ is a zero of $P_2$, so we can divide by $f_S(s)$. What is left is
\begin{equation}\label{place}
F_S\equiv m_{11}\,s+m_{12}+m_{21}\,rs+m_{22}\,r .
\end{equation}
These four real numbers are the entries of a matrix. We call it $M_S$, and we take it as the place of $S$.

\begin{theorem}[One formula, four laws]\label{formula}
Let $2\le k\le n-2$.
\begin{parts}
\item For every crease pattern, the places $M_S$ of its corners $S$ form a sheet.
\item For every real polynomial $g$ of degree at most $4$, the numbers $\nu_i=g(v_i)/\bigl(P_1(v_i)P_2(v_i)\bigr)$ are a law of this sheet.
\item Each label acts as a conformal map: there are conformal maps $T_1,\dots,T_n$ with $M_{S+i}=T_i(M_S)$ for all sets $S$ of labels without $i$. They commute, and $T_i$ multiplies all distance squares by $P_1(v_i)/P_2(v_i)$.
\item On the open sheet, the corners of each white facet lie on an ellipse, a parabola or a hyperbola if $P_2$ has two complex zeros, one double zero or two different real zeros. For the black facets the same is true with $P_1$.
\end{parts}
\end{theorem}

The polynomial $g=P_1P_2$ gives the constants. So for $n\ge5$ the sheet has at least four laws. The formula has a place for sets $S$ of every size. By (c) we get all of them if we start with $M_\emptyset=0$ and apply the maps of the labels in $S$, in any order. In terms of \eqref{F}, the map $T_i$ is
\begin{equation}\label{step}
F\mapsto\frac{(r-v_i)F+1}{s-v_i} .
\end{equation}
Figure~\ref{kinds} shows examples.

\begin{figure}[ht]\centering
\includegraphics[width=\linewidth]{kinds}
\caption{Four sheets from the formula with $n=7$ and $k=3$, open (above) and folded (below). The headings describe the zeros of $P_1$ and $P_2$. On the left, both polynomials have the same pair of complex zeros. This is a critical sheet, and all circles have the same size. Next to it is a spiral sheet with the same numbers $v_i$ and the same crease pattern. The two sheets on the right have other numbers and other patterns, and we have drawn them after a conformal map. The folded outlines are orange.}\label{kinds}
\end{figure}

\paragraph{Critical sheets and spirals.} Suppose that both polynomials have complex zeros. Let $r$ be the zero of $P_1$ and $s$ the zero of $P_2$ in the lower half plane. A conformal map of the form $M\mapsto AMD$ then takes the places to
\begin{equation}\label{complex}
x_S=F_S(r,s)\qquad\text{and}\qquad y_S=F_S(\overline r,s) .
\end{equation}
If $r=s$, then $x_S$ is the sum of the numbers $1/(s-v_i)$ with $i\in S$. These numbers lie on a circle, and we get the critical sheets \cite{GalashinC,OneCircle}. Here $T_i$ shifts the open sheet and turns the folded one. If $r\ne s$, then \eqref{F} says
\begin{equation}\label{spiral}
x_S-\frac1{s-r}=\frac1{r-s}\prod_{i\in S}\frac{r-v_i}{s-v_i} .
\end{equation}
So $T_i$ turns the open sheet around the point $1/(s-r)$ and stretches it by the factor $\abs{r-v_i}/\abs{s-v_i}$, and it stretches the folded sheet by the same factor. These are the spiral sheets of \cite[Theorem~11]{WhichSheet}, up to motions and scaling. The facets lie in circles, but now the circles have different sizes. The radius is $\abs{f_K(r)/f_K(s)}/(2\abs{\im s})$ for a white facet $K$ and $\abs{f_L(r)/f_L(s)}/(2\abs{\im r})$ for a black facet $L$.

\paragraph{Filling in.} Formula \eqref{F} has another meaning. For a fixed $s$, it is the polynomial in $r$ of degree less than $k$ that has the value $1/(s-v_i)$ at $r=v_i$ for all $i\in S$. So suppose that we know the function $1/(s-r)$ only at the numbers $v_i$ with $i\in S$, and that we fill in the rest by interpolation. Then the place of $S$ records what we get at the zeros of $P_1$.

\paragraph{One point of the Grassmannian.} The creases of these sheets are simple. By \eqref{sides} in Appendix~\ref{proofformula},
\[
F_{K+b}-F_{K+a}=(v_b-v_a)\cdot f_K(r)\cdot\frac1{f_L(s)}\qquad\text{with }L=K+a+b .
\]
So we can take $s_e=v_b-v_a$ in \eqref{momentum}, and these numbers do not depend on $P_1$ and $P_2$. In the language of \cite{Galashin} this means: for fixed $v_1,\dots,v_n$ all these sheets belong to one point of the positive Grassmannian, up to a rescaling of columns. It is a point of the critical variety of \cite{GalashinC}. The polynomials only choose the outline.

\section{There are no more than four}\label{foursec}

\begin{theorem}[At most four laws]\label{four}
Let $3\le k\le n-3$.
\begin{parts}
\item No sheet has more than four laws.
\item If $k=3$ or $k=n-3$, every sheet has exactly four laws.
\item If $4\le k\le n-4$, or if $n=7$, then every sheet with four laws is the image of a sheet of Theorem~\ref{formula} under a conformal map.
\end{parts}
\end{theorem}

Part (c) is not true for $k=3$ and $n\ge8$, as we see if we count parameters. The lines of two neighboring outer corners lie in one plane. So an outline is given by $n$ planes in the projective space of dimension $3$, and the conformal maps have $15$ dimensions. So up to conformal maps, all sheets form a family of dimension $3n-15+(k-2)(n-k-2)=k(n-k)+n-11$. The sheets of Theorem~\ref{formula} depend, up to conformal maps, only on the $n$ numbers $v_i$ and on the four coefficients of the product $P_1P_2$, and projective changes of the variable $t$ do not matter. So their family has at most $n+1$ dimensions. For $k=3$ the first number is $4n-20$. For $n=7$ both numbers are $8$, but for $n\ge8$ the first one is larger. So for $k=3$ and $n\ge8$ most sheets have four laws that do not come from the formula.

\paragraph{How the proof goes.} Let $U$ be the space of all laws of a sheet, with the constants, and suppose that it has dimension five. Each label $i$ gives a linear function on $U$, which takes the law $\nu$ to the number $\nu_i$. So each label is a point in a projective space of dimension four. In Theorem~\ref{formula} these $n$ points lie on a rational normal curve, and $v_i$ is a coordinate on it. We have to find this curve for a general sheet.

There are three steps. First, we can leave out a label $a$: the corners that contain $a$ form a sheet for the other labels, and every law of the large sheet is a law of this one if we drop the number $\nu_a$. No law gets lost, because no law is different from $0$ at one label only. (The smaller sheet can have more laws.) So we can go down to $k=3$, where every sheet has exactly four laws, and this gives (a). Second, for $k=4$ a sheet is described by $n$ points $u_1,\dots,u_n$ on a line and by its outline. Here a trick helps: we multiply laws by the function $u$. The space $U+uU$ has at most six dimensions. So it is hardly larger than $U$, and this forces $U$ to consist of all $g(u_i)/P(u_i)$ with polynomials $g$ of degree at most $4$. Third, for larger $k$ we leave out $k-4$ labels in all possible ways. This gives many curves, and any two of them share seven points or more, if we change one label at a time. Seven points determine such a curve, so all curves agree. The details are in Appendix~\ref{prooffour}.

\section{Collisions along a line}\label{linesec}

So far, a crease pattern was a largest collection of weakly separated sets. These patterns belong to the largest cell of the nonnegative Grassmannian $\Gr_{\ge0}(k,n)$. The smaller cells have crease patterns with fewer corners, and sheets are defined for them in the same way \cite[Theorem~1.3]{Galashin}. In this section we allow all of them.

\paragraph{Perfect outlines.} Suppose that all outer particles of a collision move along one line. Then only one direction of space and one of time are used, and in suitable coordinates the places of the outer corners are diagonal matrices. Each outer side changes only one of the two diagonal entries, because its momentum has the determinant $0$. Neighboring sides change different ones, because the distance square of $I_a$ and $I_{a+2}$ is not $0$. So half of the particles move to the left, half of them move to the right, and they take turns around the outline.

On the open sheet, all these corners lie on one line, so no sheet of paper has this outline. But a conformal map can change this. In terms of lines, a diagonal matrix belongs to a line that meets two fixed lines. So we call the outline of a sheet \emph{perfect} if there are two lines $\ell_1$ and $\ell_2$ that do not meet each other and that meet the lines of all outer corners. A conformal map then turns it into a collision along a line. Perfect outlines need $n=2k$ \cite[Corollary~9.7]{Galashin}. Figure~\ref{center} shows what they look like: the sides of the open outline lie on lines that touch one circle, the lines from its center to the corners halve the angles, and the folded outline lies on one line (see Appendix~\ref{proofline}). This is how perfect outlines were first defined \cite{CLR2}, \cite[Definition~9.1]{Galashin}.

\begin{figure}[ht]\centering
\includegraphics[width=.8\linewidth]{center}
\caption{A polygon with eight sides that touch one circle (gold), creased from the center to its corners. If we fold it, the whole outline comes to lie on one line. Up to maps of the form $M\mapsto AMD+B$, every perfect outline is of this kind. (The touching points may lie on extensions of the sides.)}\label{center}
\end{figure}

\paragraph{The amplitude.} Planar $\mathcal N=4$ super Yang--Mills theory is a model that physicists study because they can compute in it. The momentum of an outer particle is a product $\lambda_a\lt_a$ of a column and a row, and amplitudes depend on these two factors. So in the next theorem, an outline comes with a choice of the columns $\lambda_a$, and conformal maps act on these columns as well. In the lowest order, the amplitude for $n$ particles, divided by the simplest amplitude, can be written as a differential form of degree $4(k-2)$ on the space of these outlines, up to conformal maps \cite{HZ}. The perfect outlines form a subspace of just this dimension.

\begin{theorem}[Collisions along a line]\label{line}
Let $k\ge3$ and $n=2k$.
\begin{parts}
\item Up to conformal maps, the perfect outlines, with their columns $\lambda_a$, form the space $\Gr_{>0}(2,k)\times\Gr_{>0}(2,k)$. The first Grassmannian belongs to the particles that move to the left, and the second one to those that move to the right.
\item On this space the amplitude is, up to its sign, $\omega(A)\,\omega(B)$. Here $A$ and $B$ are the two points of $\Gr_{>0}(2,k)$, and $\omega$ is the standard form of $\Gr(2,k)$, divided by $\langle12\rangle\langle23\rangle\cdots\langle k1\rangle$.
\item Join all outer corners of a perfect outline to the place of $\ell_1$, or join them all to the place of $\ell_2$. Both times, the $2k$ triangles form a sheet, and the two crease patterns differ by an exchange of the colors. Each of the two patterns folds every perfect outline in exactly one way. Every other crease pattern folds a perfect outline in no way or in infinitely many ways.
\end{parts}
\end{theorem}

If we forget the choice of the columns, then (a) says that a perfect outline consists of two lists of $k$ points on a circle in cyclic order, and each list only counts up to projective maps of the circle.

Part (b) is a consequence of known results. Alday and Maldacena introduced this kind of collision \cite{AM09}, and Caron-Huot and He found a recursion for its amplitudes \cite{CHH,CHH2}. We only add that these outlines are the perfect ones. So the perfect outlines, and their amplitudes in the lowest order, belong to the usual theory, for particles that all move along one line. The form $\omega$ is the canonical form of $\Gr_{\ge0}(2,k)$, and the amplitude is the canonical form of the product in (a).

\paragraph{Boosts.} The space $\R^4$ is the direct sum of the two planes that belong to $\ell_1$ and $\ell_2$. Multiply the vectors of the first plane by a positive number, and leave the second plane as it is. This is a conformal map, and we call it a \emph{boost}. It maps every line that meets both $\ell_1$ and $\ell_2$ to itself. So it fixes all corners of a perfect outline, but it moves most other places. In the frame with diagonal matrices, it multiplies $m_{12}$ by a number and divides $m_{21}$ by it. This is why most patterns fold a perfect outline in infinitely many ways, if they fold it at all: we can always apply a boost. Figure~\ref{boosts} shows an example. The two patterns in Theorem~\ref{line}(c) are the exceptions, because their only inner corner is the place of $\ell_1$ or $\ell_2$, and boosts fix it.

\begin{figure}[ht]\centering
\includegraphics[width=\linewidth]{boosts}
\caption{Five sheets with the same perfect outline, a regular polygon with eight sides ($k=4$), open (above) and folded (below). In the middle is the critical sheet, and next to it are its images under two boosts. For stronger and stronger boosts, the sheets tend to the two sheets that consist of triangles (outside).}\label{boosts}
\end{figure}

\paragraph{Tiles.} An amplitude is often computed from a tiling: a list of patterns such that each outline, apart from exceptions of smaller dimension, is folded by exactly one of them, in exactly one way. The usual tilings do not work for perfect outlines \cite[Lemma~9.24]{Galashin}. By Theorem~\ref{line}(c), each of the two patterns of triangles is a tiling by itself. We can also count sheets as one if they differ by a boost. Then for $k=3$ the patterns of Section~\ref{lawsec} fold every perfect outline in exactly one way, and for $k=4$ there is a tiling by two smaller cells (Appendix~\ref{proofline}). We do not know what happens for $k\ge5$.

\section{What is known, and what is open}\label{known}

\paragraph{Sheets and laws.} Sheets that fold flat were first studied for the dimer model \cite{KLRR,CLR}. The crease patterns and their tilings are from \cite{OPS}, and the connection with amplitudes is Galashin's \cite{Galashin}. The columns of four numbers in \eqref{charge} satisfy a linear relation for each black facet, and vectors with such relations are studied in \cite{AGPR}. The extra charges, and the deformed integral with the exponent \eqref{total}, are from \cite{FLS,BHLY}. The total \eqref{total} is also known in the theory of integrable systems; see \cite{WhichSheet} for references. Affolter and M\"uhlhoff study circle patterns under the conformal group of Section~\ref{lawsec} \cite{AM}.

\paragraph{The formula.} In \cite{KLRR,CLR}, sheets are made from a dimer model: the step along a crease is the weight of the crease times two numbers, one for its white and one for its black facet, and both lists of numbers solve linear equations. In \eqref{sides} the weight is $v_b-v_a$, and the numbers are $f_K(r)$ and $1/f_L(s)$. Formula \eqref{F} adds up these steps. For $r=s$ it gives the critical sheets \cite{GalashinC,OneCircle}, and the spiral sheets are in \cite{WhichSheet}. The numbers $v_b-v_a$ are the weights of a critical dimer model, and the functions $f_L(r)/f_L(s)$ are examples of discrete exponential functions, both as in \cite{Kenyon}. If all zeros are complex, the circles of the two facets at a crease cross at the angle $\varphi_a-\varphi_b$ up to a multiple of $\pi$, where $\varphi_i$ is the sum of the arguments of $v_i-r$ and $v_i-s$. Circle patterns whose angles are such differences are called integrable \cite{BMS}. As far as we looked, we have not found the formula for general $P_1$ and $P_2$, the four laws, or Theorem~\ref{four} elsewhere. Two steps in the proof of Theorem~\ref{four} are close to known facts. That a space $U$ of functions is so special if $U+uU$ is small, is a simple case of theorems on products of codes \cite{MZ}. That seven points determine the curve is classical.

\paragraph{Collisions along a line.} The kinematics and the amplitudes are known \cite{AM09,CHH,CHH2}, for six particles also from \cite{GHK}. Perfect outlines are from \cite{CLR2}. Galashin describes them by pairs of lines \cite[Remark~9.12]{Galashin}. That creases which halve the angles bring the outline onto one line is an old idea of paper folders.

\paragraph{What is open.} We do not know which sheets have two or three laws, if there are many labels. We also do not know tilings of the perfect outlines up to boosts for $k\ge5$. And we do not know what the four laws mean for the true amplitude. There all extra charges are $0$, so only the constant law is used, and this law belongs to every sheet.

\appendix
\section{Proofs for Section~\ref{lawsec}}\label{prooflaws}

\subsection*{Proof of Theorem~\ref{laws}}

\emph{Unknown numbers.} We fix the outline. Let $\lambda_a\lt_a$ be the difference of the places of $I_{a+1}$ and $I_a$, with a column $\lambda_a$ and a row $\lt_a$. If this side lies on the white facet $K_a$, we choose $l_{K_a}=\lambda_a$. If it lies on the black facet $L_a$, we choose $m_{L_a}=\lt_a$. A sheet with this outline is given by numbers $s_e$, columns $l_K$ and rows $m_L$ for which all facets close up:
\begin{equation}\label{closing}
\sum_es_em_L=-\lt_a\text{ or }0\quad\text{around each }K,\qquad\sum_es_el_K=\lambda_a\text{ or }0\quad\text{around each }L .
\end{equation}
Here $e$ runs over the creases of the facet. All creases go counterclockwise around white facets and clockwise around black ones. The right side is $0$ if the facet has no outer side, and in this case we can still multiply $l_K$ or $m_L$ by a factor and divide the numbers $s_e$ around the facet by it.

\emph{The total.} A crease has the length $\abs{s_e}\abs{l_K}\abs{m_L}$. Around a facet without an outer side, the differences $\nu_b-\nu_a$ add up to $0$. So $\abs{l_K}$ and $\abs{m_L}$ drop out of \eqref{total} for these facets, and for the other facets they are fixed. Up to a number that belongs to the outline, $F_\nu$ is the sum of $(\nu_b-\nu_a)\log\abs{s_e}$ over all creases.

\emph{Multipliers.} We use a column $\mu_K$ as multiplier for the first equation of \eqref{closing} at $K$ and a row $\pi_L$ for the second one at $L$. The first derivative of $F_\nu$ is $0$ for all infinitesimal solutions of \eqref{closing} exactly if there are multipliers with
\[
\frac{\nu_b-\nu_a}{s_e}=\pi_Ll_K+m_L\mu_K,\qquad\sum_es_e\pi_L=0,\qquad\sum_es_e\mu_K=0 .
\]
The first equation is the derivative in $s_e$. The second one is the derivative in $l_K$, for facets $K$ without an outer side, and the third one is the derivative in $m_L$, for facets $L$ without an outer side. The first equation says $\trace J_e=\nu_b-\nu_a$. Around a white facet all matrices $J_e$ have the same column. So the second equation and \eqref{closing} together say that the $J_e$ around $K$ add up to $0$. The third equation says the same for black facets. So the multipliers exist exactly if $\nu$ is a law.

\emph{Infinitesimal solutions.} It remains to see that the infinitesimal solutions of \eqref{closing} are the infinitesimal changes of the sheet with a fixed outline, up to the factors for the facets, which do not change $F_\nu$. Let $C$ be the space of all rows $(c_1,\dots,c_n)$ for which there are numbers $u_K$, one for each white facet, that satisfy the second equation of \eqref{closing} with $u_K$ and $c_a$ in place of $l_K$ and $\lambda_a$, and $u_{K_a}=c_a$ if $K_a$ has an outer side. This is the boundary measurement of the dual graph with the weights $s_e$, up to signs \cite{Postnikov,AGPR,Galashin}. The space $C$ has dimension $k$, the numbers $u_K$ are determined by the row, and the rows orthogonal to $C$ are those that belong in the same way to the first equation. So \eqref{closing} has a solution for given $s_e$ exactly if the two rows of $\lambda$ lie in $C$ and the two rows of $\lt$ are orthogonal to $C$, and then the $l_K$ and $m_L$ are determined. In the other direction, the $s_e$ are monomials in minors of the twist of $C$, up to factors for the facets \cite{MS}. So near our sheet, the solutions of \eqref{closing}, up to these factors, correspond smoothly to the spaces $C$ between $\lambda$ and the orthogonal space of $\lt$. If we describe the spaces near a given one as graphs over it, these two conditions on $C$ are linear. So the infinitesimal solutions are the tangent vectors of a family of solutions. And a solution near a sheet is a sheet: the facets remain strictly convex, and the two sums of angles at an inner corner are multiples of $\pi$ (see \emph{Angles} in the next proof), so they do not change. \qed

\smallskip
The proof shows that the sheets with one outline form an open part of a Grassmannian $\Gr(k-2,n-4)$. For $k=2$ and $k=n-2$ this is a point, and all numbers are laws.

\subsection*{Proof of Lemma~\ref{conformal}}

We write $M'$ for the image of $M$, and $N(M)=\det(EM+D)$. For two places, the definition of $M_2'$ gives $B-M_2'D=-(A-M_2'E)M_2$, and so
\begin{equation}\label{difference}
M_1'-M_2'=(A-M_2'E)(M_1-M_2)(EM_1+D)^{-1},\qquad\det H=N(M)\det(A-M'E) .
\end{equation}
We get the second formula if we multiply $H$ by $\bigl(\begin{smallmatrix}1&M\\0&1\end{smallmatrix}\bigr)$ from the right and by $\bigl(\begin{smallmatrix}1&-M'\\0&1\end{smallmatrix}\bigr)$ from the left. So $\det(A-M'E)>0$ at all corners.

\emph{Facets.} Let $K$ be a white facet and $M_0$ the place of one of its corners. Its corners have the places $M_0+lm$ with the column $l=l_K$, where $m$ runs over the corners of a polygon. On the open sheet $x=\overline lm$ up to a shift, so this polygon is strictly convex, and it runs counterclockwise. With $G=(EM_0+D)^{-1}$ we have $N(M_0+lm)=N(M_0)(1+mGEl)$. This is positive at the corners, so it is positive on the whole polygon. By \eqref{difference} the new places are $M_0'+l'm'$ with
\[
l'=(A-M_0'E)l,\qquad m'=\frac{mG}{1+mGEl} .
\]
The map from $m$ to $m'$ is projective. Its denominator is positive on the polygon and $\det G>0$, so the new polygon is strictly convex again and runs counterclockwise. The new facet has the common column $l'$, so folding turns it. For a black facet, $M_0+lm_L$ is replaced by $M_0'+l'm_L'$ with
\[
m_L'=m_LG,\qquad l'=\frac{(A-M_0'E)l}{1+m_L'El} ,
\]
and the same argument applies. (Here both polygons of the columns $l$ run clockwise, since $x=\overline lm_L$.)

\emph{Angles.} We go around a corner $S$ counterclockwise on the open sheet, and look at the lines $\R l$ and $\R m$ in the plane, where $M_T-M_S$ is a multiple of $lm$ for the crease from $S$ to $T$. If we cross a white facet, $\R l$ stays the same, and $\R m$ turns counterclockwise by the angle of the facet at $S$. If we cross a black facet, $\R m$ stays the same, and $\R l$ turns clockwise by the angle. So the conditions for a sheet say that at an inner corner each of the two lines turns by $\pi$ in total and comes back for the first time, and that at an outer corner each of them turns by more than $0$ and less than $\pi$. By \eqref{difference}, also with $M_1$ and $M_2$ exchanged, the conformal map replaces $\R l$ by $\R(A-M_S'E)l$ and $\R m$ by $\R m(EM_S+D)^{-1}$. These are two linear maps with positive determinants that depend only on $S$. They act on the lines of the plane as homeomorphisms that keep the direction of turning. So the conditions hold for the new places, too.

\emph{Laws.} Let $e$ be the crease from $S=K+a$ to $T=K+b$. From the formulas above we get $1-m'El=1/(1+mGEl)$ on a white facet. With \eqref{difference} it follows that the new momentum of the crease is $s_e'l_K'm_L'$ with
\[
s_e'=\frac{s_e\,\varphi_K\,\gamma_L}{N(M_S)N(M_T)} ,
\]
where $\varphi_K$ and $\gamma_L$ are the values of $N$ at the corners that we used as $M_0$ for the two facets. So the length of a crease on the open sheet is multiplied by $\varphi_K'\gamma_L'/(N(M_S)N(M_T))$ with positive numbers $\varphi_K'$ and $\gamma_L'$ that belong to the facets. We put this into \eqref{total}. The numbers of the facets without an outer side drop out, because the differences $\nu_b-\nu_a$ add up to $0$ around them. For the other facets we take an outer corner as $M_0$, and then these numbers only depend on the outline. The number $\log N(M_S)$ of an inner corner $S$ drops out as well: a white facet $S-c$ with the neighbors $S-c+x$ and $S-c+y$ of $S$ contributes a multiple of $\nu_y-\nu_x$, and if we go on around $S$ through the next black facet $S+y$, we come to a crease with the same label $y$. So these contributions form a closed chain, and their sum is $0$. What remains only depends on $H$ and on the outline. So $F_\nu$ changes by the same number for all sheets with this outline. Near our sheet, $H$ takes the sheets with the old outline to those with the new outline, and $H^{-1}$ takes them back. So one sheet is a stationary point exactly if the other one is, and Theorem~\ref{laws} gives the claim. \qed

\section{Proof of Theorem~\ref{formula}}\label{proofformula}

We read a polynomial $x_1+x_2r$ as the column $\binom{x_1}{x_2}$ and a polynomial $y_1s+y_2$ as the row $(y_1,y_2)$. Then the matrix of a product $l(r)m(s)$ in the sense of \eqref{place} is the product $lm$ of the column and the row. Modulo $P_j$, multiplication by $t-v$ has the determinant $P_j(v)$. So multiplication by $f_S$ or by $1/f_S$ has a positive determinant.

\emph{Facets.} From \eqref{F} we get
\begin{equation}\label{add}
F_{S+i}=\frac{(r-v_i)F_S+1}{s-v_i}=F_S+\frac{f_S(r)}{f_S(s)}\cdot\frac1{s-v_i} .
\end{equation}
For a white facet $K$ and a black facet $L$ this gives
\begin{equation}\label{facets}
F_{K+a}=F_K+f_K(r)\cdot\frac1{f_K(s)(s-v_a)},\qquad F_{L-a}=F_L-\frac{f_L(r)}{r-v_a}\cdot\frac1{f_L(s)} .
\end{equation}
So the corners of $K$ have the common column $l_K=f_K(r)$, and those of $L$ have the common row $m_L=1/f_L(s)$. For the crease from $K+a$ to $K+b$ with $L=K+a+b$ we get
\begin{equation}\label{sides}
F_{K+b}-F_{K+a}=(v_b-v_a)\cdot f_K(r)\cdot\frac1{f_L(s)} .
\end{equation}

\emph{Convexity.} Let $P$ be $P_1$ or $P_2$, and $P(t)=t^2+pt+q$. Then $(t-v)(t+v+p)\equiv-P(v)$ modulo $P$, so
\begin{equation}\label{inverse}
\frac1{t-v}\equiv-\frac{t+v+p}{P(v)} .
\end{equation}
Let $u(v)=-(1,v+p)/P(v)$ be the row of $1/(s-v)$ for $P=P_2$. For $a<b<c$ we have $\det(u(a),u(b))=(b-a)/(P(a)P(b))$, and so
\[
\det\bigl(u(b)-u(a),u(c)-u(b)\bigr)=\frac{(b-a)P(c)+(c-b)P(a)-(c-a)P(b)}{P(a)P(b)P(c)}=\frac{(b-a)(c-b)(c-a)}{P(a)P(b)P(c)}>0 .
\]
So the rows $u(v_a)$ are the corners of a strictly convex polygon that runs counterclockwise in the order of the labels. The rows of the corners of $K$ are the images of these points under multiplication by $1/f_K(s)$, which keeps the orientation. On the open sheet $x=\overline{l_K}m$ up to a shift. So the white facets are strictly convex and run counterclockwise. For a black facet, the columns of the corners are the images of $\binom{v_a+p}1/P(v_a)$ with $P=P_1$ under multiplication by $f_L(r)$. The same computation gives a strictly convex polygon that runs clockwise, and $x=\overline lm_L$ makes it run counterclockwise. Folding turns white facets and turns black ones over, because they have a common column or a common row.

\emph{Conics.} The point $(X,Y)=u(v)$ satisfies $q_2X^2-p_2XY+Y^2+X=0$. This is an ellipse, a parabola or a hyperbola if $p_2^2-4q_2$ is negative, zero or positive, and the white facets are affine images of polygons with corners on this curve. For black facets the same is true with $P_1$. This is (d).

\emph{Angles.} By \eqref{sides}, the crease from $S$ to $S-a+x$ has the line of rows $\R\,\frac1{f_S(s)(s-v_x)}$, which only depends on $x$, and the line of columns $\R\,\frac{f_S(r)}{r-v_a}$, which only depends on $a$. By \eqref{inverse}, the line spanned by the row of $1/(s-v)$ turns counterclockwise if $v$ grows, and it turns by $\pi$ in total if $v$ runs over all of $\R$. The line spanned by the column of $1/(r-v)$ turns clockwise, and again by $\pi$ in total. Multiplication by $1/f_S(s)$ or $f_S(r)$ does not change this. Now go around $S$ counterclockwise. If we cross the white facet $S-a$, then $a$ stays, and $x$ goes up in the cyclic order to the next label of a crease, without passing $a$. If we cross the black facet $S+x$, then $x$ stays, and $a$ goes up without passing $x$. So at an inner corner the white angles add up to $\pi$ times the number of times that $x$ goes around the circle of labels, and the black angles to $\pi$ times the number of times that $a$ goes around. These are two positive whole numbers. They only depend on the crease pattern and on $S$, not on the $v_i$, $P_1$ and $P_2$. To find them, take $P_1=P_2$ with complex zeros. Then \eqref{complex} says that $x_S$ is the sum of the numbers $1/(s-v_i)$, which are the corners of a convex polygon. In this case the facets form the plabic tiling of \cite[Proposition~9.4]{OPS}. So all angles at an inner corner add up to $2\pi$, and both whole numbers are $1$.

At the outer corner $S=I_a$ we go from the side to $I_{a+1}$ to the side to $I_{a-1}$. So $x$ goes from $a+k$ up to $a-1$, and the label that we take away goes from $a$ up to $a+k-1$. The labels of $S$ are neighbors on the circle. So if a label outside of $S$ goes up without passing some label of $S$, it does not pass any label of $S$. So $x$ goes up only once, and less than once around, and the same is true for the label that we take away. Since $k\ge2$ and $n-k\ge2$, both sums lie between $0$ and $\pi$. This proves (a).

\emph{Formula \eqref{complex}.} If $F$ and $M$ belong together as in \eqref{place}, then $F(r,s)$ is the product of the row $(1,r)$, the matrix $M$ and the column $\binom s1$. For $r=s=-i$ this is $-ix$, and for $r=i$ and $s=-i$ it is $-iy$, by \eqref{matrix}. For other numbers $r=\alpha-i\beta$ and $s=\gamma-i\delta$ with $\beta,\delta>0$ we have $(1,r)=(1,-i)A$ and $\binom s1=D\binom{-i}1$ with $A=\bigl(\begin{smallmatrix}1&\alpha\\0&\beta\end{smallmatrix}\bigr)$ and $D=\bigl(\begin{smallmatrix}\delta&\gamma\\0&1\end{smallmatrix}\bigr)$. So the values at $(r,s)$ and at $(\overline r,s)$ are $-ix$ and $-iy$ for the place $AMD$. A quarter turn of both sheets is again a map of this form.

\emph{Labels as maps.} By \eqref{add}, $M_{S+i}$ is $A_iM_SD_i$ plus a fixed matrix, where $A_i$ is multiplication by $r-v_i$, and $D_i$ is multiplication by $1/(s-v_i)$. So this is a conformal map $T_i$, and it multiplies determinants of differences by $P_1(v_i)/P_2(v_i)$. If we apply \eqref{step} for two labels $i$ and $j$, we get
\[
F\mapsto\frac{(r-v_i)(r-v_j)F+(r+s-v_i-v_j)}{(s-v_i)(s-v_j)} ,
\]
and here the order does not matter. This is (c).

\emph{Laws.} Let $P=P_1P_2$, and let $R=\R[t]/(P)$ be the space of polynomials modulo $P$. It has the basis $1,t,t^2,t^3$, and we write $\tau(h)$ for the coefficient of $t^3$ in $h$. For a polynomial $g$ of degree at most $4$ and the crease from $K+a$ to $K+b$ we take the linear map
\begin{equation}\label{charges}
J_e:R\to R,\qquad J_e(h)=-(v_b-v_a)\,\tau\Bigl(\frac{gh}{f_L}\Bigr)f_K .
\end{equation}
It has rank one, or it is $0$ if $g$ is a multiple of $P$. First we compute its trace. The polynomial $(P(t)-P(v))/(t-v)$ has degree $3$ and the highest coefficient $1$, and modulo $P$ it is $-P(v)/(t-v)$. So $\tau(1/(t-v))=-1/P(v)$. If $g_4$ is the coefficient of $t^4$ in $g$, then $g(t)=g(v)+(t-v)h(t)$ with $\tau(h)=g_4$, and so
\[
\tau\Bigl(\frac g{t-v}\Bigr)=g_4-\frac{g(v)}{P(v)} .
\]
With
\begin{equation}\label{telescope}
\frac{v_b-v_a}{(t-v_a)(t-v_b)}=\frac1{t-v_b}-\frac1{t-v_a}
\end{equation}
we get $\trace J_e=-\tau\bigl(\frac g{t-v_b}\bigr)+\tau\bigl(\frac g{t-v_a}\bigr)=\nu_b-\nu_a$ for $\nu_i=g(v_i)/P(v_i)$.

Around a black facet $L$ without an outer side, $J_e(h)$ is a fixed number times $(v_b-v_a)f_{L-a-b}$. By \eqref{telescope} this is the difference of $f_{L-b}$ and $f_{L-a}$, so the sum around $L$ is $0$. Around a white facet $K$ we use \eqref{telescope} for $(v_b-v_a)/f_{K+a+b}$ in the same way.

It remains to find a basis of $R$ in which the $J_e$ have the form \eqref{charge}. Suppose first that $g$ and $P_2$ have no common zero. Then we can choose polynomials $g_3$ and $g_4'$ with $g_3\equiv-1/g$ and $g_4'\equiv-(t+p_2)/g$ modulo $P_2$, and we take the basis $1,t,P_1g_3,P_1g_4'$. The first two coordinates of an element of $R$ are its remainder modulo $P_1$. So the first two coordinates of $f_K$ are $l_K$. For a polynomial $h$, the number $\tau(P_1h)$ is the coefficient of $t$ in $h$ modulo $P_2$. If $m_L=(y_1,y_2)$, then $1/f_L\equiv y_1t+y_2$ modulo $P_2$. So $-\tau(gh/f_L)$ has the values $y_1$ at $h=P_1g_3$ and $y_2+p_2y_1-p_2y_1=y_2$ at $h=P_1g_4'$. So the upper right block of $J_e$ is $(v_b-v_a)l_Km_L$, the momentum of the crease, and $J_e$ has the form \eqref{charge}. This proves (b) for these $g$. They span the space of all polynomials of degree at most $4$, and the laws form a linear space. \qed

\section{Proof of Theorem~\ref{four}}\label{prooffour}

\subsection*{Exchanging the colors}

Let $M_S$ be the places of a sheet with $n$ labels and $k$ labels at each corner. Give the label $i$ the new name $n+1-i$. For each corner $S$, let $S'$ be the set of the new names of all labels that do not belong to $S$, and give $S'$ the transposed matrix $M_S\T$ as its place. By \eqref{matrix} this replaces $(x,y)$ by $(\overline x,y)$. So white and black facets change their roles, and because the order of the labels is reversed, all facets run counterclockwise again. We get a sheet with $n-k$ labels at each corner. In the charges \eqref{charge}, columns and rows change their roles. If $\nu$ is a law of the old sheet, then the numbers $-\nu_i$, with the new names, are a law of the new one.

\subsection*{A smaller matrix}

We use the notation of Appendix~\ref{prooflaws} and write $M_a$ for the place of $I_a$, so $M_{a+1}-M_a=\lambda_a\lt_a$. We write $\langle ab\rangle$ for $\det(\lambda_a,\lambda_b)$ and $[ab]$ for the determinant of the rows $\lt_a$ and $\lt_b$. We continue $\lambda_a$, $\lt_a$ and the rows $(c_a)$ in $C$ to all whole numbers $a$, with the factor $(-1)^{k-1}$ for each step by $n$. Then the signs can be chosen such that all $\langle a\,a{+}1\rangle$ and $[a\,a{+}1]$ are positive \cite[Corollary~5.6]{Galashin} and all maximal minors of $C$ are positive, for a suitable basis of $C$. Let $\lambda_a^\perp$ be the row with $\lambda_a^\perp\lambda_b=\langle ab\rangle$ for all $b$, and let
\[
Z_a=\bigl(\lambda_a^\perp,\,-\lambda_a^\perp M_a\bigr) .
\]
This row of four numbers is a linear function on $\R^4$. It is $0$ on the line of $M_a$, and also on the line of $M_{a+1}$, because $\lambda_a^\perp\lambda_a=0$. So it describes the plane that contains these two lines. Let $V\subset\R^n$ be the space of all rows $(Z_1h,\dots,Z_nh)$ with $h\in\R^4$.

For a row $c=(c_a)$, let $\rho_a$ be the row of two numbers with $\rho_a\lambda_a=c_a$ and $\rho_a\lambda_{a+1}=c_{a+1}$. Then $(\rho_a-\rho_{a-1})\lambda_a=0$, so there are numbers $\hc_a$ with
\begin{equation}\label{hat}
\rho_a-\rho_{a-1}=\hc_a\lambda_a^\perp .
\end{equation}
Let $\hC$ be the space of all rows $\hc$ that come from rows $c$ in $C$. The step from $C$ to $\hC$ is known as T-duality \cite{ABCGPT,Galashin}, and part (d) of the next lemma as dual conformal invariance \cite{ACC}.

\begin{lemma}[The smaller matrix]\label{small}
\begin{parts}
\item Any four neighboring columns of $V$ are linearly independent. In particular, $V$ has dimension $4$.
\item $\hC$ is a space of dimension $k-2$ that is orthogonal to $V$, and all its maximal minors are positive for a suitable basis. Near our sheet, the sheets with the same outline correspond in this way to the spaces of dimension $k-2$ that are orthogonal to $V$.
\item $\nu$ is a law exactly if $\hC$ is a stationary point of the sum over $a=1,\dots,n$ of $(\nu_{a+k}-\nu_{a+k-1})\log\Delta_{a+1,\dots,a+k-2}(\hC)$ among all these spaces.
\item Let a conformal map $H$ take the sheet to another sheet, as in Lemma~\ref{conformal}. If the rows $\hc$ and $Z_a$ belong to the old sheet, then the new sheet has rows $\hc'$ and $Z'_a$ with $\hc'_aZ'_a=\hc_aZ_aH^{-1}$ for all $a$.
\end{parts}
\end{lemma}
\begin{proof}
(a) On the line of $M_a$ both $Z_{a-1}$ and $Z_a$ are $0$, so $Z_{a-1}=(\lambda_{a-1}^\perp,-\lambda_{a-1}^\perp M_a)$. So for the determinant of four rows we get
\begin{equation}\label{fourplanes}
\det(Z_{a-1},Z_a,Z_{b-1},Z_b)=\langle a{-}1\,a\rangle\langle b{-}1\,b\rangle\det(M_a-M_b) .
\end{equation}
For $b=a+2$ the last factor is $\det(\lambda_a\lt_a+\lambda_{a+1}\lt_{a+1})=\langle a\,a{+}1\rangle[a\,a{+}1]>0$.

(b) The map $c\mapsto\hc$ is linear. It takes $c$ to $0$ exactly if all $\rho_a$ are equal, that is, if $c$ is a combination of the two rows of $\lambda$. The sum of all $\hc_aZ_a$ consists of $\sum_a(\rho_a-\rho_{a-1})=0$ and
\[
-\sum_a(\rho_a-\rho_{a-1})M_a=\sum_a\rho_a(M_{a+1}-M_a)=\sum_ac_a\lt_a .
\]
So $\hc$ is orthogonal to $V$ exactly if $c$ is orthogonal to $\lt$. So $c\mapsto\hc$ maps the rows orthogonal to $\lt$ onto the rows orthogonal to $V$, because the dimensions $(n-2)-2$ and $n-4$ agree. By Appendix~\ref{prooflaws}, near our sheet the sheets with our outline are the spaces $C$ that contain the rows of $\lambda$ and are orthogonal to $\lt$. That the minors are positive is \cite[Proposition~3.13]{Galashin}.

(c) From \eqref{hat} we get
\begin{equation}\label{back}
c_b=\rho_a\lambda_b+\sum_{a<j<b}\hc_j\langle jb\rangle\qquad\text{for }b\ge a .
\end{equation}
We take a basis of $C$ that contains the two rows of $\lambda$, and for the minor of $C$ with the columns $a,\dots,a+k-1$ we subtract combinations of these two rows from the others. This makes the first two columns of the other rows $0$, and by \eqref{back} the rest is the product of a part of $\hC$ and a triangular matrix. So
\begin{equation}\label{minors}
\Delta_{a,\dots,a+k-1}(C)=\langle a\,a{+}1\rangle\langle a{+}1\,a{+}2\rangle\cdots\langle a{+}k{-}2\,a{+}k{-}1\rangle\,\Delta_{a+1,\dots,a+k-2}(\hC) .
\end{equation}
Between two sheets with the same outline, $F_\nu$ changes by as much as the sum of $(\nu_{a+k}-\nu_{a+k-1})\log\Delta_{a,\dots,a+k-1}(C)$ \cite[Theorem~9(b)]{WhichSheet}. Now \eqref{minors} and Theorem~\ref{laws} give the claim.

(d) We write $M'$, $s_e'$, $l_K'$ and so on for the new sheet, as in the proof of Lemma~\ref{conformal}. Let $c$ be a row in $C$ with its numbers $u_K$. Because of \eqref{closing} there are rows $\chi_S$, one for each corner $S$, with $\chi_{K+b}-\chi_{K+a}=s_eu_Km_L$ on all creases and $\chi_{I_{a+1}}-\chi_{I_a}=c_a\lt_a$ on all outer sides. (For the two rows of $\lambda$, we can take the two rows of the places $M_S$.) We put $\chi_S'=\chi_S(EM_S+D)^{-1}$. Let $S$ and $T$ be two corners of a white facet $K$. Then $M_T-M_S=l_Km$ and $\chi_T-\chi_S=u_Km$ with the same row $m$, and so
\begin{equation}\label{chi}
\chi_T'-\chi_S'=\bigl(\chi_T-\chi_S'(EM_T+D)\bigr)(EM_T+D)^{-1}=(u_K-\chi_S'El_K)\,m(EM_T+D)^{-1} .
\end{equation}
By \eqref{difference}, the rows of the new places satisfy the same formula, with the entries of $Al_K$ in place of $u_K$. So we can repeat the computation in the proof of Lemma~\ref{conformal}. On a crease it gives $\chi_T'-\chi_S'=s_e'u_K'm_L'$ with the same number $s_e'$ as there. Here $u_K'=u_K-\chi_0'El_K$, and $\chi_0'$ belongs to the corner of $K$ with the place $M_0$. So the numbers $u_K'$ belong to a row $c'$ of the new sheet, and $\chi'_{I_{a+1}}-\chi'_{I_a}=c_a'\lt_a'$.

Let $S=I_{a+1}$. We use \eqref{chi} for the two outer sides at $S$, with $\lambda_a$ and $c_a$ in place of $l_K$ and $u_K$. So the columns $\lambda_a'$ and $\lambda_{a+1}'$ are multiples of $(A-M_S'E)\lambda_a$ and $(A-M_S'E)\lambda_{a+1}$, and $c_a'$ and $c_{a+1}'$ are the same multiples of $(\rho_a-\chi_S'E)\lambda_a$ and $(\rho_a-\chi_S'E)\lambda_{a+1}$. This says $\rho_a'=(\rho_a-\chi_S'E)(A-M_S'E)^{-1}$. Let $\bar A$ and $\bar E$ be the upper and the lower left block of $H^{-1}$. If we invert the matrices that we used for \eqref{difference}, we get
\[
(A-M_S'E)^{-1}=\bar A-M_S\bar E,\qquad(EM_S+D)^{-1}E(A-M_S'E)^{-1}=-\bar E .
\]
So $\rho_a'=\rho_a(\bar A-M_{a+1}\bar E)+\chi_{I_{a+1}}\bar E$. With $\chi_{I_{a+1}}-\chi_{I_a}=c_a\lt_a=\rho_a(M_{a+1}-M_a)$ we can also write $\rho_a'=\rho_a(\bar A-M_a\bar E)+\chi_{I_a}\bar E$. We subtract the first formula for $a-1$ from the second one for $a$ and get
\[
\rho_a'-\rho_{a-1}'=(\rho_a-\rho_{a-1})(\bar A-M_a\bar E)=\hc_a\lambda_a^\perp(\bar A-M_a\bar E) .
\]
The left side consists of the first two entries of $\hc_a'Z_a'$, and the right side of the first two entries of $\hc_aZ_aH^{-1}$. Both $Z_a'$ and $Z_aH^{-1}$ describe the plane that contains the lines of $M_a'$ and $M_{a+1}'$, so they are proportional. So $\hc_a'Z_a'=\hc_aZ_aH^{-1}$.
\end{proof}

\subsection*{One label less}

\begin{lemma}\label{less}
\begin{parts}
\item Let $3\le k\le n-3$. If a law is $0$ at all labels but one, it is $0$ at this label, too.
\item Let $k\ge3$, and let $a$ be a label. The corners $S$ that contain $a$, with the names $S-a$, form a sheet for the other $n-1$ labels, with $k-1$ in place of $k$. If $\nu$ is a law of the whole sheet, then $\nu$ without $\nu_a$ is a law of this part.
\item Let $k\le n-3$. The same is true for the corners that do not contain $a$, with the same $k$.
\end{parts}
\end{lemma}
\begin{proof}
(a) Suppose that $\nu_c=1$ and that all other $\nu_i$ are $0$. By Lemma~\ref{small}(c), $\hC$ is a stationary point of
\[
\log\Delta_{c-k+1,\dots,c-2}(\hC)-\log\Delta_{c-k+2,\dots,c-1}(\hC)
\]
among the spaces orthogonal to $V$. We take a basis of $\hC$ and change its rows by arbitrary rows orthogonal to $V$. The derivative of the difference is the sum of $A_i\,d\hC_i$ over all $i$, where $\hC_i$ is the column $i$ and $A_i$ is a row. For a stationary point, each coordinate of $(A_1,\dots,A_n)$ lies in $V$. Now $A_i=0$ for all $i$ outside of $c-k+1,\dots,c-1$, and $A_{c-k+1}\ne0$, because this column occurs in only one of the two minors. So $V$ contains a vector that is not $0$ but is $0$ at $n-k+1\ge4$ neighboring places. This contradicts Lemma~\ref{small}(a).

(b) Take a crease pattern $\mathcal T'$ for the other labels and add $a$ to all its corners. These sets are weakly separated from each other, so some crease pattern $\mathcal T$ contains them \cite[Theorem~1.3]{OPS}. No other corner of $\mathcal T$ contains $a$, because $\mathcal T'$ cannot be enlarged. A white facet $K$ of $\mathcal T$ with $a\in K$ has only corners with $a$. A white facet without $a$ has at most one corner with $a$. A black facet $L$ with $a\in L$ has at most one corner without $a$, namely $L-a$. We cut this corner off. (A triangle with this corner disappears.) What is left are just the facets of $\mathcal T'$, and they are convex and folded as before.

Now go around a corner $S$ of the part, in the pattern $\mathcal T$. If there is a crease from $S$ to a corner without $a$, then the white facet on this crease is $S-a$, which does not belong to the part, and the black facets next to it lose an angle at $S$. So both sums of angles are smaller than before, and they are less than $\pi$. This happens only on the rim of the part, because around an inner corner of $\mathcal T'$ the facets of $\mathcal T'$ close up. If a corner on the rim of the part has no such crease, then it is an outer corner of the whole sheet, and both sums are less than $\pi$ already. On the rim, both sums are positive: from one outer side of $\mathcal T'$ to the next, both labels of the crease change, since $k-1\ge2$ and $n-k\ge2$, so we cross facets of both colors. So the part is a sheet.

If $\nu$ is a law of the whole sheet, we keep the charges \eqref{charge} on the creases of the part. The line along which a corner $L-a$ was cut off is an outer side of the part. (A white facet on its other side would overlap with $L$ in $\mathcal T$.) So a facet of $\mathcal T'$ without an outer side has the same creases as in $\mathcal T$, and its charges still add up to $0$.

(c) Exchange the colors and use (b).
\end{proof}

\subsection*{Parts (a) and (b)}

Let $U$ be the space of all laws, with the constants. First let $k=3$. Then $\hC$ consists of the multiples of one row $\hc$ of positive numbers. By Lemma~\ref{small}(c), $\nu$ is a law exactly if the numbers
\[
A_i=\frac{\nu_{i+2}-\nu_{i+1}}{\hc_i}
\]
form a vector in $V$. In the other direction, every vector $A$ in $V$ occurs, because $\hc$ is orthogonal to $V$ and so the numbers $A_i\hc_i$ add up to $0$. So $\dim U=\dim V+1=5$. For $k=n-3$ we exchange the colors. This proves (b).

For $4\le k\le n-3$ we leave out $k-3$ labels, one after the other. By Lemma~\ref{less}, $U$ is mapped into the space of laws of a sheet with $n-k+3$ labels and with $3$ in place of $k$, and no law is mapped to $0$ on the way. So $\dim U\le5$. This proves (a).

\subsection*{The sheets of the formula}

We keep the notation $P=P_1P_2$, $R=\R[t]/(P)$ and $\tau$ of Appendix~\ref{proofformula}, so $\tau(h)$ is the coefficient of $t^3$ in $h$. Let $\Pi_S\subset R$ be the plane spanned by $f_S$ and $tf_S$. Let $K_a=\{a+1,\dots,a+k-1\}$, and for $k\ge3$ let $E_a=\{a+2,\dots,a+k-2\}$.

\begin{lemma}\label{linesof}
Take the places $M_S$ of Theorem~\ref{formula}.
\begin{parts}
\item There is an invertible linear map $\Psi:\R^4\to R$ that takes the line of $M_S$ to $\Pi_S$, for every set $S$ of labels.
\item Let $k\ge3$. The space $\hC$ consists of rows $\hc$, one for each linear function $\psi$ on the polynomials of degree less than $k-2$, such that for all $a$ and all $h\in\R^4$
\begin{equation}\label{product}
\hc_a\cdot Z_ah=(v_{a+k-1}-v_{a+1})\cdot\psi(f_{E_a})\cdot\tau\Bigl(\frac{\Psi(h)}{f_{K_a}}\Bigr) .
\end{equation}
\end{parts}
\end{lemma}
\begin{proof}
(a) Let $\tau_2(h)$ be the coefficient of $s$ in a polynomial $h(s)$ modulo $P_2(s)$. For $h(s)=h_0+h_1s$ we have $h(r)=\tau_2\bigl(h(s)(r+s+p_2)\bigr)$, and $r+s+p_2=(P_2(r)-P_2(s))/(r-s)$. Now take $h$ of degree at most $1$ and let $\eta$ be $hf_S$ modulo $P_2$. Then
\begin{equation}\label{graph}
h(r)f_S(r)-\eta(r)=P_2(r)\,\tau_2\Bigl(\frac{h(s)f_S(r)-\eta(s)}{r-s}\Bigr)=P_2(r)\,\tau_2\bigl(F_S(r,s)\,\eta(s)\bigr) .
\end{equation}
With $\eta=\eta_0+\eta_1s$ we have $\tau_2(\eta)=\eta_1$ and $\tau_2(s\eta)=\eta_0-p_2\eta_1$. So by \eqref{place}, modulo $P_1$ the last factor in \eqref{graph} is the polynomial of the column $M_S\zeta$ with $\zeta=\binom{\eta_0-p_2\eta_1}{\eta_1}$. Let $\Psi$ take $\binom u\zeta$ to $P_2$ times the polynomial $u_1+u_2t$, plus $\eta_0+\eta_1t$. This map is invertible, because $1,t,P_2,tP_2$ is a basis of $R$. In $R$, the product of $P_2$ and a polynomial only depends on the polynomial modulo $P_1$. So \eqref{graph} says $\Psi\binom{M_S\zeta}\zeta=hf_S$ in $R$. If $h$ runs over all polynomials of degree at most $1$, then $\zeta$ runs over $\R^2$.

(b) The products in \eqref{product} do not change if we multiply $\lambda_a$ and the column $a$ of $C$ by the same number, because then $\hc_a$ is divided by it. So we may take $\lambda_a=f_{K_a}(r)$, by \eqref{sides}. Then the space $C$ consists of the rows $c_a=\varphi(f_{K_a})$, where $\varphi$ is a linear function on the polynomials of degree less than $k$. To see this, we take $s_e=v_b-v_a$ and $u_K=\varphi(f_K)$ in Appendix~\ref{prooflaws}. Since $(v_b-v_a)f_{L-a-b}=f_{L-b}-f_{L-a}$, the sum of all $s_eu_K$ around a black facet is $0$, or $(v_{a+k}-v_a)\varphi(f_{K_a})$ for a facet $L_a$ with an outer side. In the second case, the column $\lambda_a$ of Appendix~\ref{prooflaws} has the same factor $v_{a+k}-v_a$, by \eqref{sides}. And only $\varphi=0$ gives the row $0$, because any $k$ neighboring polynomials $f_{K_a}$ are independent. (Only the last one is not $0$ at $v_{a+k-1}$, where $a$ is the first index. Among the others only the last one is not $0$ at $v_{a+k-2}$, and so on.)

Take a column $x$, as a polynomial modulo $P_1$. Let $D_a=K_a\cap K_{a+1}$, and write $x\equiv f_{D_a}q\equiv f_{D_{a-1}}\bar q$ modulo $P_1$ with polynomials $q$ and $\bar q$ of degree at most $1$. By the definition of $\rho_a$ we have $\rho_ax=\varphi(f_{D_a}q)$ and $\rho_{a-1}x=\varphi(f_{D_{a-1}}\bar q)$. The polynomial $f_{D_a}q-f_{D_{a-1}}\bar q$ has degree at most $k-1$, and it is divisible by $f_{E_a}$ and by $P_1$. So it is $\kappa P_1f_{E_a}$ with a number $\kappa$, and
\[
(t-v_{a+k-1})\,q-(t-v_{a+1})\,\bar q=\kappa P_1 .
\]
For $t=v_{a+1}$ this gives $q(v_{a+1})$. Let $N_a$ be the product of $P_1(v_i)$ over $i\in K_a$. Then
\[
\lambda_a^\perp x=\det(f_{D_a}(t-v_{a+1}),f_{D_a}q)=-\frac{N_a}{P_1(v_{a+1})}\,q(v_{a+1})=\frac{\kappa N_a}{v_{a+k-1}-v_{a+1}} .
\]
With $(\rho_a-\rho_{a-1})x=\kappa\,\varphi(P_1f_{E_a})$ and \eqref{hat} we get $\hc_a=(v_{a+k-1}-v_{a+1})\,\varphi(P_1f_{E_a})/N_a$. We put $\psi(f)=\varphi(P_1f)$.

Finally, $Z_ah=N_a\,\tau(\Psi(h)/f_{K_a})$. Both sides are linear functions of $h$ that are $0$ on the lines of $M_a$ and $M_{a+1}$, because for $\Psi(h)$ in $\Pi_{I_a}$ or $\Pi_{I_{a+1}}$ the quotient is a polynomial of degree at most $2$. So they are proportional. For $h=\binom u0$ the left side is $\det(f_{K_a},u)=N_a\det(1,u/f_{K_a})$, computed modulo $P_1$, and this is $N_a$ times the coefficient of $t$ in $u/f_{K_a}$ modulo $P_1$. The right side is $N_a\tau(P_2u/f_{K_a})$, which is the same number.
\end{proof}

By Lemma~\ref{linesof}(a), the sheet of Theorem~\ref{formula} depends only on $v_1,\dots,v_n$ and $P=P_1P_2$, up to conformal maps. A projective change of the variable $t$ does not change it either, up to conformal maps: if $t=(\alpha\hat t+\beta)/(\gamma\hat t+\delta)$, then $f_S$ and $tf_S$ span $\hat f_S$ and $\hat t\hat f_S$, divided by $(\gamma\hat t+\delta)^{k+1}$, for every set $S$ of $k$ labels. This factor is the same for all $S$, and it is invertible modulo $P$ if $P$ has the degree $4$ before and after the change.

\subsection*{Four labels at each corner}

Let $k=4$ and $n\ge7$, and suppose that $\dim U=5$. We show that there are real numbers $v_i$, a real polynomial $P$ of degree $4$ with $P(v_i)\ne0$, and an invertible linear map $\Theta$ from $\R^4$ to $R=\R[t]/(P)$ that takes the line of $M_S$ to $\Pi_S$ for every set $S$ of four labels.

\emph{Points on a line.} $\hC$ has two rows. By Lemma~\ref{small}(b), any two of its columns are independent, and they turn in one direction. So in a suitable basis the column $i$ is $e_i\binom1{u_i}$, with $e_i\ne0$ and with different real numbers $u_1,\dots,u_n$ in cyclic order. For a function $h$ on the labels, we write $h[i,j]=(h_j-h_i)/(u_j-u_i)$ for a slope, and
\[
\beta(h)_i=\frac1{e_i}\bigl(h[i,i+1]-h[i-1,i]\bigr)
\]
for the bend at the label $i$, where the labels go around the circle. We have $\beta(h)=0$ exactly for $h=\alpha+\alpha'u$ with numbers $\alpha$ and $\alpha'$. All vectors $\beta(h)$ are orthogonal to $\hC$. Because of the dimensions, every vector orthogonal to $\hC$ occurs. So the space $W$ of all $h$ with $\beta(h)\in V$ has the dimension $4+2=6$.

\emph{Laws.} Let $c_i=\nu_{i+2}$. By Lemma~\ref{small}(c), $\nu$ is a law exactly if the sum of $(c_{i+1}-c_i)\log\Delta_{i,i+1}(\hC)$ is stationary. We change the two rows of $\hC$ by rows $w$ and $w'$ that are orthogonal to $V$. The derivative of $\log\Delta_{i,i+1}$ is
\[
\frac{w_iu_{i+1}-w_i'}{e_i(u_{i+1}-u_i)}+\frac{w_{i+1}'-w_{i+1}u_i}{e_{i+1}(u_{i+1}-u_i)} .
\]
We collect the terms with $w_i$ and $w_i'$. With $(uc)[i,j]=u_j\,c[i,j]+c_i=u_i\,c[i,j]+c_j$, the derivative of the sum is
\[
\sum_i\bigl(\beta(uc)_iw_i-\beta(c)_iw_i'\bigr) .
\]
So $\nu$ is a law exactly if $c$ and $uc$ both lie in $W$. In the rest of this step, we write $U$ for the space of the functions $c$ that belong to the laws. So $U+uU\subset W$.

\emph{A chain of spaces.} If $uU$ were contained in $U$, then $U$ would contain all polynomials in $u$, and so all functions on the $n$ labels. This is impossible, since $\dim U=5$. So $U+uU$ has more than five dimensions, and $U+uU=W$. Let $U_0=U$, and let $U_{j+1}$ be the space of all $c\in U_j$ with $uc\in U_j$. Then
\[
\dim U_{j+1}=2\dim U_j-\dim(U_j+uU_j) .
\]
So $\dim U_1=4$. For $j\ge1$ the space $U_j+uU_j$ is contained in $U_{j-1}$, so $\dim U_j-\dim U_{j+1}\le\dim U_{j-1}-\dim U_j$. So the dimension falls by at most $1$ in each step, and $U_4$ contains a function $w\ne0$. Then $w,uw,\dots,u^4w$ lie in $U$. If $w$ were different from $0$ at only one, two, three or four labels, then $w$ times a suitable polynomial in $u$ of degree at most $3$ would be different from $0$ at just one label, in contradiction to Lemma~\ref{less}(a). So $w$ is different from $0$ at five or more labels, and $U$ consists of all functions $w\,g(u)$ with polynomials $g$ of degree at most $4$. Since $U$ contains the constants, there is such a polynomial $P$ with $w\,P(u)=1$ at all labels. By another choice of the basis of $\hC$, which is a projective change of $u$, we can reach that $P$ has the degree $4$, and by a factor for $w$ that its highest coefficient is $1$.

\emph{The outline.} So $U$ consists of all $g(u)/P(u)$ with $\deg g\le4$, and $W=U+uU$ of all $g(u)/P(u)$ with $\deg g\le5$. Every polynomial of degree at most $5$ is the sum of $(\alpha+\alpha'u)P$ and a polynomial of degree at most $3$. So $V$ consists of all $\beta(g/P)$ with $\deg g\le3$, and different polynomials $g$ give different vectors. So there is an invertible linear map $\Theta$ from $\R^4$ to the space $R$ of these polynomials with $Z_ih=\beta(g/P)_i$ for $g=\Theta(h)$. Put $v_{i+2}=u_i$. The bend at $i$ is $(u_{i+1}-u_{i-1})/e_i$ times the second divided difference of $g/P$ at $u_{i-1}$, $u_i$ and $u_{i+1}$. This is the sum of the residues of $g/(Pf_{K_i})$ at these three points, where $K_i=\{i+1,i+2,i+3\}$. All residues of this function add up to $0$, and those at the zeros of $P$ add up to $\tau(g/f_{K_i})$. So
\[
Z_ih=-\frac{v_{i+3}-v_{i+1}}{e_i}\,\tau\Bigl(\frac{\Theta(h)}{f_{K_i}}\Bigr) .
\]
The rows of $\hC$ are $\hc_i=e_i\,\psi(t-v_{i+2})$, where $\psi$ is a linear function on the polynomials of degree at most $1$. So up to the sign of $\Theta$, the products $\hc_i\cdot Z_ih$ are given by formula \eqref{product}, with $\Theta$ in place of $\Psi$.

\emph{All corners.} The sheet is determined by these products. Indeed, we may multiply $Z_i$ and divide the column $i$ of $\hC$ by the same number. The rows $Z_i$ determine $\lambda_i$, $M_i$ and $\lt_i$, and $\hC$ and $\lambda$ determine $C$ by \eqref{back}. The places of all sets $S$ are then given by \cite[Lemma~1]{WhichSheet}. In each step we only need rational functions. So the line of $M_S$ is given by rational functions of the numbers $v_i$, the coefficients of $P$ and the entries of $\Theta$. We claim that $\Theta$ takes it to $\Pi_S$. This is a list of identities between rational functions, so it is enough to know them on an open set. For the sheets of Theorem~\ref{formula} they hold with $\Theta=\Psi$, by Lemma~\ref{linesof}. By Lemma~\ref{small}(d), they also hold with $\Theta=\Psi H^{-1}$ for the images of these sheets under conformal maps $H$ near the identity. If $P_1$ and $P_2$ have four different zeros, all polynomials near $P_1P_2$ are products of the same kind. So we know the identities on an open set, and they are always true.

\subsection*{Part (c)}

Let $4\le k\le n-4$, and suppose that $\dim U=5$. For a set $A$ of $k-4$ labels, the corners that contain $A$ form a sheet with $n-k+4\ge8$ labels and with $4$ in place of $k$. By Lemma~\ref{less}, no law gets lost if we leave out the labels in $A$. So $U$ is the whole space of laws of the smaller sheet, and by the last step there are points $v_i^A$ for the labels $i\notin A$ and a polynomial $P_A$ such that $U$, without the labels in $A$, consists of all $g(v_i^A)/P_A(v_i^A)$ with $\deg g\le4$.

\emph{One curve.} Each label $i$ is a point in the projective space of dimension $4$ that belongs to the dual space of $U$: the linear function $\nu\mapsto\nu_i$. For $i\notin A$ these points lie on a rational normal curve with the coordinate $v_i^A$. If $A$ and $A'$ differ in one label, then at least $n-k+3\ge7$ labels lie outside of both. Through seven points in general position there is at most one rational normal curve \cite[Theorem~1.18]{Harris}. So the two curves are the same, and by going on we see that all labels lie on one curve. We take one coordinate for it, and we get one number $v_i$ for each label. (The coordinate can be chosen such that $\infty$ is not one of these points and not a zero of one of the $P_A$.) Any four labels lie outside of some set $A$, so the numbers $v_i$ are different and in cyclic order.

\emph{One polynomial.} For the same $A$ and $A'$, every law $\nu\in U$ has two descriptions, $\nu_i=g(v_i)/P_A(v_i)=g'(v_i)/P_{A'}(v_i)$, at seven labels or more. So $g\mapsto g'$ is a linear map on the space of polynomials of degree at most $4$ with $g'(v_i)=q_ig(v_i)$, where $q_i=P_{A'}(v_i)/P_A(v_i)$. A projective map that fixes six points in general position is the identity. So all $q_i$ are equal, and $P_{A'}$ is a multiple of $P_A$. We take the highest coefficients to be $1$, and then all $P_A$ are one polynomial $P$.

\emph{One conformal map.} For each $A$, the last step gives a linear map $\Theta_A:\R^4\to R$ that takes the line of $M_S$ to $\Pi_{S\setminus A}$, for all corners $S$ that contain $A$. Let $\Theta_A'$ be $\Theta_A$, followed by multiplication by $f_A$. It takes the line of $M_S$ to $\Pi_S$. Let $A$ and $A'$ differ in one label, and let $B=A\cup A'$. The map $\Theta_{A'}'\Theta_A'^{-1}$ takes $\Pi_{B\cup J}$ to itself for all sets $J$ of three labels outside of $B$. Two of these planes, for $J$ and $J'$ with two common labels, have the line spanned by $f_{B\cup J\cup J'}$ in common, and so this line is mapped to itself. Each plane $\Pi_{B\cup J}$ contains $n-k\ge4$ such lines. So the map is a multiple of the identity on each of these planes, with the same factor on planes that meet, and hence on all of $R$. So $\Theta_{A'}'$ is a multiple of $\Theta_A'$, and after a change of factors all these maps are one map $\Theta$. Every corner $S$ contains some set $A$. So $\Theta$ takes the line of $M_S$ to $\Pi_S$ for all corners $S$.

\emph{The signs of $P$.} Now let $4\le k\le n-3$, and let $\Theta$ be a map that takes the line of $M_S$ to $\Pi_S$ for all $S$. For two sets $S$ and $T$ of $k$ labels, let $[S,T]$ be the determinant of $f_S$, $tf_S$, $f_T$ and $tf_T$ in the basis $1,t,t^2,t^3$. Multiplication by $t-v_i$ has the determinant $P(v_i)$. So if $S\cap T$ has $k-2$ labels,
\begin{equation}\label{resultant}
[S,T]=\prod_{i\in S\cap T}P(v_i)\prod_{i\in S\setminus T}\ \prod_{j\in T\setminus S}(v_i-v_j) .
\end{equation}
On the other hand, $[S,T]=\det\Theta\cdot g_Sg_T\cdot\det(M_S-M_T)$, where $g_S$ is the determinant of the change of basis in the line of $S$. Take a set $D$ of $k+2$ labels, and six of its labels $a,b,c,d,e,f$ in cyclic order. Let $S_1=D-a-b$, $S_2=D-c-d$ and $S_3=D-e-f$. The corners that contain $S_1\cap S_2$ and are contained in $D$ form a sheet with the four labels $a,b,c,d$ and with $2$ in place of $k$, by Lemma~\ref{less}. In this sheet $S_2$ and $S_1$ are the outer corners $\{a,b\}$ and $\{c,d\}$. So the end of the proof of Lemma~\ref{small}(a) shows $\det(M_{S_1}-M_{S_2})>0$, and the same is true for the other two pairs. So $[S_1,S_2]\,[S_2,S_3]\,[S_1,S_3]$ has the sign of $\det\Theta$. In \eqref{resultant} the differences $v_i-v_j$ give a positive product, because no two of the pairs $\{a,b\}$, $\{c,d\}$ and $\{e,f\}$ separate each other on the circle. And each $P(v_i)$ with $i\in D$ occurs once or three times. So the product of $P(v_i)$ over $i\in D$ has the same sign for all sets $D$ of $k+2\le n-1$ labels. If we exchange one label of $D$, we see that all $P(v_i)$ have the same sign.

\emph{The end.} So between two neighboring points $v_i$ and $v_{i+1}$ on the circle $\R\cup\{\infty\}$ the polynomial $P$ has an even number of zeros. We choose the coordinate such that $v_1<\dots<v_n$, and such that $\infty$ lies between $v_n$ and $v_1$ with all zeros of $P$ in this interval on one side of it. Then we can order the four zeros of $P$ in two pairs, each of which consists of two conjugate complex numbers or of two real numbers in one interval. So $P=P_1P_2$ with real polynomials $P_1$ and $P_2$ that are positive at all $v_i$. By Lemma~\ref{linesof}(a), the map $H=\Theta^{-1}\Psi$ takes the sheet of Theorem~\ref{formula} with these numbers to our sheet. Its determinant is positive: for the sets $S_1$, $S_2$ and $S_3$ above, the three numbers $\det(M_{S_i}-M_{S_j})$ are positive in both sheets, and by \eqref{difference} the map multiplies their product by $(\det H)^3$ and a positive number. This proves (c) for $4\le k\le n-4$.

For $n=7$ and $k=4$ we have $\dim U=5$ by (b). The step for four labels gives a map $\Theta$ for the whole sheet, and we finish in the same way. For $n=7$ and $k=3$ we exchange the colors. This replaces the line of a matrix by its orthogonal plane, after a fixed linear map of $\R^4$. If the lines belong to the planes $\Pi_S$, then the orthogonal planes belong to those planes of $R$ that are orthogonal to the $\Pi_S$ for the pairing $\tau(gh)$. These are the planes $\frac1{f_S}\{\alpha+\beta t\}$. With $1/f_S=f_{S^c}/f_{\{1,\dots,n\}}$, where $S^c$ contains the labels outside of $S$, they are the planes $\Pi_{S^c}$, up to one common factor. After the change $t\mapsto-t$, which reverses the order, this is again a sheet of Theorem~\ref{formula}. \qed

\section{Proof of Theorem~\ref{line}}\label{proofline}

The matrix $\hC$ and the space $V$ of Appendix~\ref{prooffour} are defined for all crease patterns. An outline and its columns $\lambda_a$, with the signs chosen as there, determine the rows $Z_a$, and the $Z_a$ determine the outline and the columns. A conformal map $H$ takes the plane that $Z_a$ describes to the plane that $Z_aH^{-1}$ describes. We let it act on the columns $\lambda_a$ such that $Z_a$ becomes $Z_aH^{-1}$. So up to conformal maps, an outline with its columns is the same as the space $V$. For the crease patterns of one cell, the sheets with a given outline correspond to the matrices $\hC$ in one cell of $\Gr_{\ge0}(k-2,n)$ that are orthogonal to $V$, and this gives a one-to-one correspondence between cells \cite[Sections~3.4 and~8]{Galashin}. We write $[abcd]$ for the determinant of the rows $Z_a$, $Z_b$, $Z_c$ and $Z_d$.

\emph{Two lines.} Let $\ell_1$ and $\ell_2$ be as in the definition of a perfect outline. The lines of $I_a$ and $I_{a+1}$ meet in one point. If this point were on neither $\ell_1$ nor $\ell_2$, then the plane of the two lines would contain two points of $\ell_1$ and two points of $\ell_2$, so it would contain both, and they would meet. So the point lies on one of them, and then $Z_a$ is $0$ on the other one. If $Z_a$ and $Z_{a+1}$ were both $0$ on $\ell_2$, then the lines of $I_a$, $I_{a+1}$ and $I_{a+2}$ would go through one point of $\ell_1$, and the distance square of $I_a$ and $I_{a+2}$ would be $0$. So the two cases take turns, and $n$ is even. We name the lines such that $Z_a$ is $0$ on $\ell_1$ for even $a$ and on $\ell_2$ for odd $a$. So $V=V_1\oplus V_2$, where $V_1$ is a plane of vectors that are $0$ at all even places, and $V_2$ is a plane of vectors that are $0$ at all odd places. In the other direction, each space of this form comes from two such lines.

\emph{Part (a).} Let $\langle ab\rangle_1$ be the minor of $V_1$ with the $a$-th and the $b$-th odd place, and $\langle ab\rangle_2$ the minor of $V_2$ with the $a$-th and the $b$-th even place. A determinant $[ijkl]$ with two odd and two even places is, up to a sign, a product of one minor of each kind. By \cite[Theorem~8.3]{Galashin}, the spaces $V$ that belong to outlines are given by two conditions. All $[i\,i{+}1\,j\,j{+}1]$ are positive, with the usual sign for a step around, and the numbers $[1\,2\,3\,j]$ with $j=4,\dots,n$ change their sign $k-2$ times. For $1\le a<b\le\frac n2$ the first condition says
\[
\langle ab\rangle_1\langle ab\rangle_2<0,\quad\langle a\,b{+}1\rangle_1\langle ab\rangle_2>0,\quad\langle a{+}1\,b\rangle_1\langle ab\rangle_2>0,\quad\langle a{+}1\,b{+}1\rangle_1\langle ab\rangle_2<0 ,
\]
as long as the places exist and are different. So $(-1)^{a+b}\langle ab\rangle_1$ has the same sign for all $a<b$, and $(-1)^{a+b}\langle ab\rangle_2$ has the other sign. The numbers $[1\,2\,3\,j]$ are $0$ for odd $j$, and for $j=2b$ they are a fixed multiple of $\langle1b\rangle_2$. So they change their sign $\frac n2-2$ times, and the second condition says $n=2k$. Then the inequalities with a step around hold as well, because they only say that $\frac n2-k$ is even. If we multiply the $a$-th odd place and the $a$-th even place by $(-1)^a$ and choose the orientations of the two planes, then all minors are positive, and we get two points of $\Gr_{>0}(2,k)$. In the other direction, two such points give a space $V$ that satisfies both conditions. This proves (a), if every such space belongs to a sheet. We show this for (c).

\emph{Part (b).} Let $\mathcal R_{n,j}$ be the amplitude with $n$ particles, divided by the simplest one, in which the Grassmann variables have the degree $4j$. For collisions along a line, Caron-Huot and He give the recursion \cite[(2.7)]{CHH2}
\[
\mathcal R_{n,j}=\mathcal R_{n-2,j}+\sum_{i=3,5,\dots,n-3}(n{-}1\,1\,i)\bigl([n{-}2\,n\,i{+}1]-[n{-}2\,n\,i{-}1]\bigr)\sum_{j_1+j_2=j-1}\mathcal R_{i+1,j_1}\mathcal R_{n-i-1,j_2} .
\]
Here the brackets $(abc)$ only depend on odd labels, the brackets $[abc]$ with three entries only on even labels, both change their sign if we exchange two entries, and $\mathcal R_{2,0}=1$. We claim that $\mathcal R_{n,j}=0$ if $n\ge4$ and $2j>n-4$, and we compute the case $n=2j+4$. If both smaller amplitudes have at least four particles, then the terms can only be different from $0$ if $2j_1+2j_2\le(i+1-4)+(n-i-1-4)=n-8$, that is, $2j\le n-6$. So for $2j\ge n-4$ only $i=n-3$ is left, with $j_2=0$. For $2j>n-4$ this term and $\mathcal R_{n-2,j}$ are $0$ by induction. For $2j=n-4$, $\mathcal R_{n-2,j}$ is $0$, and
\[
\mathcal R_{n,j}=-(n{-}1\,1\,n{-}3)\,[n{-}2\,n\,n{-}4]\,\mathcal R_{n-2,j-1} ,
\]
where the smaller amplitude has the labels $1,\dots,n-3,n$. By induction, $\mathcal R_{2k,k-2}$ is a product of $k-2$ brackets with odd labels and $k-2$ brackets with even labels, up to the sign. Each of these two products has one bracket for each triangle in a triangulation of a polygon with $k$ corners. Such a product is the square of the only invariant of highest degree, divided by $\langle12\rangle\langle23\rangle\cdots\langle k1\rangle$. In \cite{CHH2} this is written out for six and for eight particles. In this recursion, half of the Grassmann variables are $0$, those that belong to the entries of $Z_a$ that are $0$ for perfect outlines. So if we replace the Grassmann variables by the differentials of the $Z_a$, as in \cite{HZ}, we get the restriction of the form to the perfect outlines, and the square becomes the standard form of $\Gr(2,k)$. This proves (b).

\emph{Part (c), the triangles.} The line $\ell_1$ meets the lines of all outer corners. For even $a$ it lies in the plane $Z_a$ with the lines of $I_a$ and $I_{a+1}$, so these three lines are candidates for the corners of a white triangle. For odd $a$ the lines of $I_a$ and $I_{a+1}$ meet in a point of $\ell_1$, and we have a candidate for a black triangle. For $\ell_2$ the colors are exchanged.

Now let a sheet consist of $2k$ triangles around one inner corner, in alternating colors. Let the triangle at the side from $I_a$ to $I_{a+1}$ be black. By Appendix~\ref{prooflaws} there are two numbers $s$ and $s'$ with $c_a=s\,c_{a-1}+s'c_{a+1}$ for all rows $c$ in $C$, also for the two rows of $\lambda$. From $\rho_{a-1}\lambda_a=c_a$ and $\rho_{a-1}\lambda_{a-1}=c_{a-1}$ we get $\rho_{a-1}\lambda_{a+1}=c_{a+1}$. So $\rho_{a-1}=\rho_a$ and $\hc_a=0$. So $\hC$ is $0$ in the columns of all black outer sides. The numbers $u_K$ of the $k$ white triangles can be chosen freely. So $C$ has the dimension $k$, and $\hC$ has the dimension $k-2$. By \eqref{hat}, the sum of all $\hc_a\lambda_a^\perp$ is $0$, so in the $k$ columns of the white sides $\hC$ is the whole orthogonal space of the two rows of $\lambda$. So up to signs, the maximal minors in these columns are the numbers $\langle ab\rangle$ for two white sides $a$ and $b$. None of them is $0$: if we go around the inner corner, then the line $\R l_K=\R\lambda_a$ turns only in the black triangles, always in one direction and by $\pi$ in total, so it is different in all white triangles. By \cite[Proposition~3.13]{Galashin}, the minors of $\hC$ have no different signs. So $\hC$ lies in the cell in which the columns of the black sides are $0$ and all maximal minors of the other $k$ columns are positive. In the other direction, each crease pattern of this cell consists of these triangles: other patterns could only come from square moves \cite{Postnikov,OPS}, which need an inner corner with four creases, and here the inner corner has $2k\ge6$ creases.

Let $V=V_1\oplus V_2$ be as in (a). A matrix $\hC$ whose odd columns are $0$ is orthogonal to $V$ exactly if its even part is orthogonal to $V_2$. Since the rank is $k-2$, the even part is the whole orthogonal space of $V_2$ in the even places. Its maximal minors are the minors of $V_2$ up to the signs $(-1)^{a+b}$, so by (a) all of them have the same sign. So there is exactly one such matrix, and it lies in the cell. The same is true with odd and even exchanged. So every space $V$ in (a) belongs to a sheet, and each of the two patterns folds every perfect outline in exactly one way. The line of the inner corner lies in all planes $Z_a$ of the white sides. So it is $\ell_1$ or $\ell_2$.

\emph{Part (c), all other patterns.} Suppose that a cell contains a matrix $\hC$ that is orthogonal to $V$. Multiply all even columns of $\hC$ by a positive number. (By Lemma~\ref{small}(d), this is what a boost does.) The result lies in the same cell and is orthogonal to $V$. So the cell contains infinitely many such matrices, unless the row space of $\hC$ does not change. In this case the row space is the direct sum of an odd and an even part. So each connected component of the matroid of $\hC$ has only odd places or only even places. The components form a noncrossing partition of the $2k$ places on a circle \cite{ARW}. A noncrossing partition in which no block contains both odd and even places has at least $k+1$ blocks. (Together, a noncrossing partition of $2k$ places and its complement have $2k+1$ blocks \cite{Kreweras}. Here neighboring places never lie in one block, so every block of the complement has at least two of the $2k$ gaps, and the complement has at most $k$ blocks.) By (a), $V_1$ has the rank $2$ on any two odd places. So if $J$ is a set of at least two odd places, the vectors that are $0$ outside of $J$ and orthogonal to $V_1$ form a space of dimension $\abs J-2$, and for a single place there is only $0$. The same is true for even places. So a component is a single column that is $0$, or its rank is at most its size minus $2$. Let there be $z$ components of the first kind and $d$ of the second. Then $z+d\ge k+1$, and
\[
k-2\le(2k-z)-2d=2k-(z+d)-d\le k-1-d .
\]
Since $d\ge1$, this gives $d=1$, $z+d=k+1$ and $z=k$. So the only component of the second kind has $k$ places, and these are all odd or all even places. This is one of the two cells above. \qed

For the patterns of Section~\ref{lawsec}, all maximal minors of $\hC$ are positive. If we multiply the even columns by larger and larger numbers, the row space of $\hC$ tends to a space in which all odd columns are $0$, and for smaller and smaller numbers to one in which all even columns are $0$. These are the two sheets of triangles, as Figure~\ref{boosts} shows.

\subsection*{The shape of a perfect outline}

We show that every perfect outline looks like Figure~\ref{center}. By (c), both lines have places $Q_1$ and $Q_2$, the inner corners of the two sheets of triangles. The determinant of $Q_1-Q_2$ is not $0$, because the lines do not meet.

Suppose that it is positive. Then a map of the form $M\mapsto AMD+B$ with $\det A,\det D>0$, which takes sheets to sheets, brings the two places to $(r,0)$ and $(-r,0)$ with $r>0$. All outer corners have the distance square $0$ from both. So $\abs{x-r}=\abs y=\abs{x+r}$ for their places $(x,y)$, and the open outline lies on one line. But this outline encloses all facets, and their areas add up to a positive number. So the determinant is negative.

Now we can bring the two places to $(0,ir)$ and $(0,-ir)$ with $r>0$. Then $\abs{y-ir}=\abs x=\abs{y+ir}$ for the outer corners. So all $y$ are real, and the folded outline lies on one line. The triangle on the open sheet with the corners $0$, $x_{I_a}$ and $x_{I_{a+1}}$ has the same side lengths as the triangle with the corners $ir$, $y_{I_a}$ and $y_{I_{a+1}}$. So its height over the outer side is $r$, and the outer side lies on a line that touches the circle with the radius $r$ around $0$. Two neighboring sides point in opposite directions on the folded sheet, because otherwise the distance square of $I_a$ and $I_{a+2}$ would not be positive. So the two triangles at $x_{I_{a+1}}$ have the same angle there, and the line to the center halves the angle of the outline.

\subsection*{Tiles up to boosts}

By Theorem~\ref{line}(a), an outline is a pair of spaces $V_1$ and $V_2$. The odd part of $\hC$ has to be orthogonal to $V_1$ and the even part to $V_2$. For $k=3$ both parts are single rows, each of them is determined up to a factor, and its entries have one sign. So $\hC$ is determined up to a boost. For $k=4$, each part consists of four points on a projective line, in cyclic order. So we have two such lines with the points $A_1,\dots,A_4$ and $B_1,\dots,B_4$, and up to boosts $\hC$ is a projective map $\theta$ from the second line to the first one such that the points take turns:
\[
A_1\le\theta(B_1)\le A_2\le\theta(B_2)\le A_3\le\theta(B_3)\le A_4\le\theta(B_4)\le A_1 .
\]
Take the cell in which the columns $1$ and $2$ of $\hC$ are parallel, and so are $3$ and $4$, and $5$ and $6$. Here $\theta$ takes $B_1,B_2,B_3$ to $A_1,A_2,A_3$. So $\theta$ is unique, and the only condition is that $\theta(B_4)$ comes after $A_4$. In the cell in which the columns $1$ and $2$, $3$ and $4$, and $7$ and $8$ are parallel, $\theta$ takes $B_1,B_2,B_4$ to $A_1,A_2,A_4$, and the condition is that $\theta(B_3)$ comes after $A_3$. If the fourth of four points moves on and the others stay, their cross-ratio changes in one direction, and if the third point moves on, it changes in the other direction. So one of the two conditions says that the cross-ratio of the $B_i$ is larger than that of the $A_i$, and the other one says that it is smaller. If the two cross-ratios are different, exactly one of the conditions holds.

\section*{A note on process}\addcontentsline{toc}{section}{A note on process}
{\small
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The numerical checks that come with this paper illustrate the statements and enter no proof.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\end{document}